\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Social Choice Theory: Arrow's Impossibility Theorem and May's Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{ArrowMay.lean}, namespace \texttt{ArrowMay}) of two foundational theorems of mathematical social choice theory: Arrow's Impossibility Theorem (1951) and May's Theorem (1952). Working solely in Lean's core library---with no Mathlib, no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms---we formalize strict linear preference orders over finite alternatives $\mathrm{Fin}\,m$, preference profiles over finite electorates $\mathrm{Fin}\,n$, social welfare functions (SWFs), Weak Pareto (Unanimity), Independence of Irrelevant Alternatives (IIA), and Dictatorship. We establish: (i) uniqueness of dictators, impossibility for empty electorates ($n = 0$, $m \ge 2$), Condorcet's paradox on a $3$-voter, $3$-alternative profile, uniqueness of Condorcet winners, sharpness of $m \ge 3$ via two-alternative simple majority rule for odd $n \ge 3$, and full independence of Arrow's axioms (via dictatorship, constant rules, and the Borda count for $n \ge 2$, $m \ge 3$); (ii) the ultrafilter (decisive-coalition) proof of Arrow's Impossibility Theorem for all $m \ge 3$, proving the Field Expansion Lemma, ultrafilter closure of globally decisive coalitions, and principality of every finite ultrafilter on $\mathrm{Fin}\,n$; (iii) an independent pivotal-voter proof following Geanakoplos (2005), proving the Extremal Lemma, existence of a pivotal voter per alternative, local dictation, coincidence of pivotal voters across alternatives, and global dictation; and (iv) May's Theorem characterizing simple majority rule on two alternatives via Anonymity, Neutrality, and Positive Responsiveness, both in the classic three-valued (tie-allowing) setting and in the strict-order setting for odd electorates, together with independence counterexamples for all three May axioms. All 34 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, and only standard Lean axioms (2 using no axioms, 1 using \texttt{propext, Quot.sound}, 1 using \texttt{propext, Classical.choice}, and 30 using \texttt{propext, Classical.choice, Quot.sound}).
\end{abstract}


\section{Introduction}
Social choice theory analyzes how individual preference orderings over a set of alternatives can be aggregated into a collective ranking satisfying normative fairness and rationality axioms \cite{arrow1951,sen1970,gaertner2009}. Two theorems define the boundary between impossibility and characterization:
\begin{itemize}
\item \textbf{Arrow's Impossibility Theorem (1951):} Whenever there are at least $m \ge 3$ alternatives, every social welfare function aggregating strict linear orders into a strict linear order that satisfies Unanimity (Weak Pareto) and Independence of Irrelevant Alternatives (IIA) must be dictatorial.
\item \textbf{May's Theorem (1952):} On exactly $m = 2$ alternatives, simple majority rule is the unique social decision rule satisfying Anonymity, Neutrality, and Positive Responsiveness \cite{may1952}.
\end{itemize}

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{ArrowMay.lean}, namespace \texttt{ArrowMay}, 2{,}509 lines, 118{,}294 bytes). Every definition, lemma, and theorem is machine-checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library. No external libraries, \texttt{sorry} placeholders, \texttt{native\_decide} calls, or custom axioms are used. The complete verification log and \texttt{\#print axioms} audit of 34 key declarations are stored in \texttt{anc/verification.log}.

\section{Strict Linear Orders and Social Welfare Functions}

We model a strict linear order on $\mathrm{Fin}\,m$ as a structure \texttt{StrictOrder m} carrying a relation $\succ$ (\texttt{rel}) satisfying irreflexivity (\texttt{irrefl}), transitivity (\texttt{trans}), and totality on distinct elements (\texttt{total}). From these axioms we derive asymmetry (\texttt{StrictOrder.asymm}), distinctness (\texttt{StrictOrder.ne\_of\_rel}), complement equivalence on distinct pairs (\texttt{StrictOrder.not\_rel\_iff\_of\_ne}), and extensionality (\texttt{StrictOrder.ext}).

To build preference profiles uniformly without tedious case analyses, we define lexicographic bucket orders \texttt{score2Order score tie}, where higher \texttt{score} strictly wins and ties are broken by an existing strict order \texttt{tie}. Specializing \texttt{tie} to the canonical index order \texttt{std m} yields \texttt{scoreOrder}, which in turn generates:
\begin{itemize}
\item \texttt{moveTop r x} and \texttt{moveBottom r x}, which move alternative $x$ to the top or bottom of $r$ while preserving the relative ranking of all other alternatives;
\item \texttt{top2Order a b}, \texttt{top3Order a b c}, and \texttt{sandwichOrder a x b}, which place two or three specified alternatives at the top of the ranking in the indicated strict order.
\end{itemize}
We also prove the combinatorial utility \texttt{StrictOrder.exists\_third}: for $m \ge 3$ and any $a, b \in \mathrm{Fin}\,m$, there exists $c \in \mathrm{Fin}\,m$ distinct from both $a$ and $b$.

A \emph{preference profile} is a function $p : \mathrm{Fin}\,n \to \mathrm{StrictOrder}\,m$ (\texttt{Profile n m}), and a \emph{social welfare function} (SWF) is a map $F : \mathrm{Profile}\,n\,m \to \mathrm{StrictOrder}\,m$ (\texttt{SWF n m}). The three Arrovian axioms are:
\begin{definition}[Arrovian Axioms]
Let $F : \mathrm{SWF}\,n\,m$.
\begin{enumerate}
\item \emph{Unanimity (Weak Pareto):} for all $p, a, b$, $(\forall i,\; a \succ_{p_i} b) \implies a \succ_{F(p)} b$ (\texttt{Unanimous}).
\item \emph{Independence of Irrelevant Alternatives (IIA):} for all $p, q, a, b$, $(\forall i,\; a \succ_{p_i} b \iff a \succ_{q_i} b) \implies (a \succ_{F(p)} b \iff a \succ_{F(q)} b)$ (\texttt{IIA}).
\item \emph{Dictatorship:} voter $i \in \mathrm{Fin}\,n$ is a dictator if for all $p, a, b$, $a \succ_{p_i} b \implies a \succ_{F(p)} b$ (\texttt{IsDictator}). We say $F$ is \emph{non-dictatorial} if $\neg \exists i,\; \mathrm{IsDictator}(F, i)$ (\texttt{NonDictatorial}).
\end{enumerate}
\end{definition}

Two immediate structural facts hold for all $m \ge 2$: dictators are unique (\texttt{dictator\_unique}), and for $n = 0$ no SWF satisfies Unanimity (\texttt{arrow\_empty\_voters\_impossible}), because every pair $(a, b)$ is vacuously unanimously preferred in both directions, contradicting asymmetry.

\subsection{Implementation Note on Classical Indicators}
Because core Lean~4's \texttt{omega} tactic can conflict with a locally shadowed \texttt{Classical.propDecidable} instance in the presence of decidable equality on \texttt{Bool} and \texttt{Fin}, the formalization isolates classical case decisions inside two small wrappers, \texttt{cdec P : Bool} and \texttt{cif P a b}. This keeps \texttt{omega} and all constructive decidability instances completely clean and avoids kernel reflection mismatches.

\section{Finite Counting, Condorcet's Paradox, and Axiom Independence}

We develop constructive finite counting (\texttt{finCount}) and summation (\texttt{finSum}) over the duplicate-free canonical enumeration \texttt{finList n} of $\mathrm{Fin}\,n$, establishing monotonicity, strict monotonicity, index splitting (\texttt{finCount\_split\_at}, \texttt{finSum\_split\_at}, \texttt{finSum\_pair\_lt}), complement partitioning (\texttt{finCount\_partition}), and permutation invariance via list erasure (\texttt{length\_le\_of\_subset\_nodup}, \texttt{finCount\_perm}).

Using these primitives, we verify the complete logical boundary around Arrow's theorem:

\begin{proposition}[Independence and Sharpness of Arrow's Axioms]
\leavevmode
\begin{enumerate}
\item \emph{Dropping Non-Dictatorship:} For every $i \in \mathrm{Fin}\,n$, the projection \texttt{dictatorSWF i} satisfies \texttt{Unanimous}, \texttt{IIA}, and \texttt{IsDictator} (\texttt{dictatorSWF\_unanimous\_iia}).
\item \emph{Dropping Unanimity:} For every $m \ge 2$ and any fixed $r : \mathrm{StrictOrder}\,m$, the constant rule \texttt{constSWF r} satisfies \texttt{IIA} and \texttt{NonDictatorial}, while failing \texttt{Unanimous} (\texttt{constSWF\_iia\_nondictatorial}).
\item \emph{Dropping IIA (Borda Count):} Defining the Borda score of $a$ in $r$ as the number of alternatives strictly below $a$ (\texttt{bordaScore}) and summing across voters (\texttt{totalBorda}), the tie-broken Borda SWF \texttt{bordaSWF} satisfies \texttt{Unanimous} for all $n \ge 1$ (\texttt{bordaSWF\_unanimous}) and \texttt{NonDictatorial} for all $n \ge 2$, $m \ge 3$ (\texttt{bordaSWF\_nondictatorial}).
\item \emph{Sharpness of $m \ge 3$:} On $m = 2$ alternatives and any odd $n \ge 3$, strict majority rule \texttt{strictMajoritySWF n} satisfies \texttt{Unanimous}, \texttt{IIA}, and \texttt{NonDictatorial} (\texttt{arrow\_two\_alt\_nondictatorial}).
\end{enumerate}
\end{proposition}
\begin{proof}
Parts~(1) and~(2) are direct. For~(3), if $a \succ_{p_i} b$ for every voter $i$, transitivity and irreflexivity strictly increase every voter's Borda score for $a$ over $b$, yielding unanimity. To rule out any dictator $i$ when $n \ge 2$ and $m \ge 3$, assign voter $i$ a profile with $a$ first and $b$ second (scores $m-1$ and $m-2$) and every voter $j \ne i$ a profile with $b$ first and $a$ last (scores $m-1$ and $0$); choosing one $j \ne i$, \texttt{finSum\_pair\_lt} yields $\mathrm{totalBorda}(a) < \mathrm{totalBorda}(b)$, contradicting $a \succ_{F(p)} b$. Part~(4) checks unanimity and IIA directly via \texttt{cdec} and rules out any dictator $i$ by putting $0 \succ 1$ solely at $i$ and $1 \succ 0$ at the remaining $n - 1 \ge 2$ voters.
\end{proof}

We also define strict majority preference (\texttt{strictMajorityPref}) and Condorcet winners (\texttt{IsCondorcetWinner}), proving that any profile admits at most one Condorcet winner (\texttt{condorcet\_winner\_unique}) and verifying Condorcet's paradox (\texttt{condorcet\_cycle\_3x3}): the $3$-voter, $3$-alternative cyclic profile $(0 \succ 1 \succ 2,\; 1 \succ 2 \succ 0,\; 2 \succ 0 \succ 1)$ yields strict majorities $0 \succ 1$, $1 \succ 2$, and $2 \succ 0$, so no strict linear order agrees with pairwise majority rule.

\section{Arrow's Impossibility Theorem: Ultrafilter Proof}

Following the decisive-coalition / ultrafilter method \cite{kirman1972,arrow1951}, let $S : \mathrm{Fin}\,n \to \mathrm{Prop}$ be a coalition. We say $S$ is \emph{almost decisive} for $(a, b)$ (\texttt{AlmostDecisive F S a b}) if $a \ne b$ and whenever all voters in $S$ prefer $a \succ b$ and all voters outside $S$ prefer $b \succ a$, society chooses $a \succ b$. It is \emph{decisive} for $(a, b)$ (\texttt{Decisive F S a b}) if $S$ unanimously preferring $a \succ b$ suffices regardless of $\neg S$, and \emph{globally decisive} (\texttt{GloballyDecisive F S}) if it is decisive for every ordered pair of distinct alternatives.

\begin{lemma}[Field Expansion Lemma]
Let $m \ge 3$ and suppose $F : \mathrm{SWF}\,n\,m$ satisfies \texttt{Unanimous} and \texttt{IIA}. If $S$ is almost decisive for some pair $(a, b)$, then $S$ is globally decisive (\texttt{almostDecisive\_to\_globallyDecisive}).
\end{lemma}
\begin{proof}
For any $c \notin \{a, b\}$, two elementary profile constructions expand almost decisiveness to full decisiveness on adjacent pairs:
\begin{itemize}
\item \emph{Right expansion (\texttt{almostDecisive\_expand\_right}):} Put $S$ on $a \succ b \succ c$ and split $\neg S$ between $b \succ a \succ c$ and $b \succ c \succ a$ to match an arbitrary target profile $p$ on $(a, c)$. Almost decisiveness yields $a \succ_{F} b$, unanimity yields $b \succ_{F} c$, transitivity gives $a \succ_{F} c$, and IIA transfers this to $p$.
\item \emph{Left expansion (\texttt{almostDecisive\_expand\_left}):} Dually, put $S$ on $c \succ a \succ b$ and split $\neg S$ between $c \succ b \succ a$ and $b \succ c \succ a$ to deduce \texttt{Decisive F S c b}.
\end{itemize}
Chaining at most four applications of right and left expansion reaches every distinct pair $(x, y)$, including the reversed pair $(b, a)$ and pairs of the form $(b, y)$.
\end{proof}

Define the structure \texttt{UltrafilterOn n} for a family of predicates $\mathcal{U} \subseteq \mathcal{P}(\mathrm{Fin}\,n)$ containing the universe, excluding the empty set, upward-closed, closed under binary intersections, and containing either $S$ or $\neg S$ for every $S$.

\begin{lemma}[Finite Ultrafilter Principality]
Every ultrafilter $\mathcal{U}$ on $\mathrm{Fin}\,n$ contains a singleton $\{i\}$ (\texttt{ultrafilter\_principal}), and satisfies $S \in \mathcal{U} \iff S(i)$ for all $S$ (\texttt{ultrafilter\_unique}).
\end{lemma}
\begin{proof}
By downward induction on $k \le n$ with hypothesis $\{j \mid j < k\} \in \mathcal{U}$. At $k = 0$ this implies $\emptyset \in \mathcal{U}$, a contradiction. At $k + 1$, split on $\{k\} \in \mathcal{U}$: if true we are done; otherwise $\neg\{k\} \in \mathcal{U}$, and intersecting with $\{j \mid j < k + 1\}$ yields $\{j \mid j < k\} \in \mathcal{U}$.
\end{proof}

\begin{theorem}[Arrow's Impossibility Theorem --- Ultrafilter Proof]
For all $n, m \in \mathbb{N}$ with $m \ge 3$ and every $F : \mathrm{SWF}\,n\,m$, if $F$ satisfies \texttt{Unanimous} and \texttt{IIA}, then $F$ has a dictator (\texttt{arrow\_impossibility\_ultrafilter}). Consequently, $\neg(\mathrm{Unanimous}(F) \wedge \mathrm{IIA}(F) \wedge \mathrm{NonDictatorial}(F))$ (\texttt{arrow\_no\_nondictatorial}).
\end{theorem}
\begin{proof}
The globally decisive coalitions form an ultrafilter \texttt{arrowUltrafilter hm hU hIIA}: the grand coalition is decisive by unanimity (\texttt{decisive\_univ}); $\emptyset$ is not decisive by unanimity and asymmetry (\texttt{decisive\_not\_empty}); upward closure is immediate (\texttt{decisive\_upward}); complementarity follows from totality on a two-block profile plus Field Expansion (\texttt{decisive\_compl}); and binary intersection closure follows from a four-region Condorcet profile on $\{0, 1, 2\}$ ($S \cap T$: $0 \succ 1 \succ 2$, $S \setminus T$: $2 \succ 0 \succ 1$, $T \setminus S$: $1 \succ 2 \succ 0$, $\neg S \cap \neg T$: $2 \succ 1 \succ 0$) giving $0 \succ_F 1 \succ_F 2$ and hence \texttt{AlmostDecisive F (S $\cap$ T) 0 2}, followed by Field Expansion (\texttt{decisive\_inter}). Principality yields a singleton $\{i\}$ that is globally decisive, so $i$ is a dictator.
\end{proof}

\section{Arrow's Impossibility Theorem: Pivotal-Voter Proof}

As a second, independent proof, we formalize Geanakoplos's pivotal-voter argument \cite{geanakoplos2005}.

\begin{lemma}[Extremal Lemma]
If $F : \mathrm{SWF}\,n\,m$ satisfies \texttt{Unanimous} and \texttt{IIA}, and every voter ranks alternative $b$ either strictly at the top or strictly at the bottom in profile $p$, then $F(p)$ also ranks $b$ strictly at the top or strictly at the bottom (\texttt{extremal\_lemma}).
\end{lemma}
\begin{proof}
Suppose for contradiction that there exist $a, c \ne b$ with $a \succ_{F(p)} b$ and $b \succ_{F(p)} c$ (so $a \ne c$ by asymmetry). Construct $q$ by replacing top-$b$ rankings with $b \succ c \succ a$ and bottom-$b$ rankings with $c \succ a \succ b$. Then $p$ and $q$ agree pointwise on $(a, b)$ and $(b, c)$, so IIA and transitivity give $a \succ_{F(q)} c$, while unanimity gives $c \succ_{F(q)} a$, contradicting asymmetry.
\end{proof}

Define the flipping sequence \texttt{seqProf b k} in which voters with index $< k$ rank $b$ at the bottom (via \texttt{moveBottom}) and voters with index $\ge k$ rank $b$ at the top (via \texttt{moveTop}). Voter $i^*$ is \emph{pivotal} for $b$ (\texttt{IsPivotal F b iStar}) if $b$ is strictly at the top of $F(\mathrm{seqProf}\,b\,i^*)$ and strictly at the bottom of $F(\mathrm{seqProf}\,b\,(i^* + 1))$.

\begin{theorem}[Arrow's Impossibility Theorem --- Pivotal-Voter Proof]
Let $m \ge 3$ and suppose $F : \mathrm{SWF}\,n\,m$ satisfies \texttt{Unanimous} and \texttt{IIA}.
\begin{enumerate}
\item For every $b \in \mathrm{Fin}\,m$, there exists a pivotal voter $i^*$ for $b$ (\texttt{pivotal\_voter\_exists'}).
\item Any pivotal voter $i^*$ for $b$ dictates every pair $(a, c)$ with $a, c \ne b$ (\texttt{pivotal\_voter\_is\_local\_dictator}).
\item For any $c \ne b$, the pivotal voter $j^*$ for $c$ equals $i^*$ (\texttt{pivotal\_voters\_coincide}).
\item Consequently, $i^*$ is a global dictator (\texttt{pivotal\_voter\_is\_dictator}), and $F$ has a dictator (\texttt{arrow\_impossibility\_pivotal}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) applies the Extremal Lemma by downward induction from $k = n$ (where $b$ is unanimously bottom) to $k = 0$ (where $b$ is unanimously top). For~(2), given any profile $p$ with $a \succ_{p_{i^*}} c$, form $q$ by putting $a \succ b \succ c$ at $i^*$, moving $b$ to the bottom of $p_i$ for $i < i^*$, and moving $b$ to the top of $p_i$ for $i > i^*$. Comparing $q$ with $\mathrm{seqProf}\,b\,(i^* + 1)$ on $(a, b)$ gives $a \succ_{F(q)} b$; comparing with $\mathrm{seqProf}\,b\,i^*$ on $(b, c)$ gives $b \succ_{F(q)} c$; transitivity gives $a \succ_{F(q)} c$; and IIA transfers this back to $p$. For~(3), pick $a \notin \{b, c\}$; if $j^* < i^*$ then $j^*$ forces $a \succ b$ in $\mathrm{seqProf}\,b\,i^*$, and if $j^* > i^*$ then $j^*$ forces $b \succ a$ in $\mathrm{seqProf}\,b\,(i^* + 1)$, both contradicting pivotality of $i^*$. For~(4), given any $(x, y)$ with $x \succ_{p_{i^*}} y$, choose $c \notin \{x, y\}$; the pivotal voter for $c$ equals $i^*$ (directly if $c \ne b$, or via a fourth/auxiliary alternative $d \notin \{b, x\}$ if $c = b$) and locally dictates $(x, y)$.
\end{proof}

\section{May's Theorem for Two Alternatives}

Following May (1952) \cite{may1952}, we model two-alternative preferences allowing ties by the inductive type \texttt{Vote} with constructors \texttt{pos} ($+1$), \texttt{tie} ($0$), and \texttt{neg} ($-1$), equipped with the reversal involution \texttt{negVote} and orders \texttt{voteLe} ($\mathrm{neg} \le \mathrm{tie} \le \mathrm{pos}$) and \texttt{voteLt} ($\mathrm{neg} < \mathrm{tie} < \mathrm{pos}$). A \emph{social decision rule} is a function $f : (\mathrm{Fin}\,n \to \mathrm{Vote}) \to \mathrm{Vote}$ (\texttt{Rule n}). Simple majority rule (\texttt{simpleMajority}) returns \texttt{pos} if $\mathrm{countPos}(p) > \mathrm{countNeg}(p)$, \texttt{neg} if $\mathrm{countNeg}(p) > \mathrm{countPos}(p)$, and \texttt{tie} otherwise.

We define permutations \texttt{Perm n} as explicit bijections on $\mathrm{Fin}\,n$, with identity, inverse, composition, transpositions (\texttt{Perm.swap}), and succ-lifting (\texttt{Perm.liftSucc}). By induction on $n$ using transpositions to match $q(0)$, any two vote profiles with equal \texttt{countPos} and \texttt{countNeg} differ by a permutation (\texttt{count\_eq\_imp\_perm}).

The three May axioms on $f : \mathrm{Rule}\,n$ are:
\begin{itemize}
\item \emph{Anonymity} (\texttt{Anonymous}): $f(p \circ \sigma) = f(p)$ for every permutation $\sigma : \mathrm{Perm}\,n$.
\item \emph{Neutrality} (\texttt{Neutral}): $f(\mathrm{negVote} \circ p) = \mathrm{negVote}(f(p))$.
\item \emph{Positive Responsiveness} (\texttt{PosResponsive}): whenever $p_i \le q_i$ for all $i$ and $p_i < q_i$ for some $i$, if $f(p) \in \{\mathrm{tie}, \mathrm{pos}\}$ then $f(q) = \mathrm{pos}$.
\end{itemize}

\begin{theorem}[May's Theorem (1952)]
For every $n \in \mathbb{N}$ and every rule $f : \mathrm{Rule}\,n$,
\[
(\mathrm{Anonymous}(f) \wedge \mathrm{Neutral}(f) \wedge \mathrm{PosResponsive}(f)) \iff f = \mathrm{simpleMajority} \qquad (\texttt{mays\_theorem}).
\]
\end{theorem}
\begin{proof}
Sufficiency (\texttt{simpleMajority\_satisfies\_may}) follows from permutation invariance of vote counts (\texttt{countVote\_perm}), swapping of \texttt{countPos} and \texttt{countNeg} under \texttt{negVote} (\texttt{countVote\_neg}), and strict margin increase under \texttt{voteLt} (\texttt{count\_margin\_strict}). For necessity (\texttt{may\_implies\_simpleMajority}):
\begin{enumerate}
\item If $\mathrm{countPos}(p) = \mathrm{countNeg}(p)$, then $\mathrm{negVote} \circ p$ has the same counts as $p$, so \texttt{count\_eq\_imp\_perm}, Anonymity, and Neutrality imply $\mathrm{negVote}(f(p)) = f(p)$, forcing $f(p) = \mathrm{tie}$.
\item If $\mathrm{countPos}(p) > \mathrm{countNeg}(p)$, let $k = \mathrm{countPos}(p) - \mathrm{countNeg}(p) \ge 1$. Constructively lowering $k$ votes from \texttt{pos} to \texttt{tie} (\texttt{exists\_lower\_pos\_to\_tie}) produces a tied profile $p_0 \le p$ with at least one strict increase; step~(1) gives $f(p_0) = \mathrm{tie}$, and Positive Responsiveness forces $f(p) = \mathrm{pos}$.
\item If $\mathrm{countNeg}(p) > \mathrm{countPos}(p)$, apply step~(2) to $\mathrm{negVote} \circ p$ and invert by Neutrality to obtain $f(p) = \mathrm{neg}$.
\end{enumerate}
\end{proof}

We prove independence of all three May axioms:
\begin{itemize}
\item For $n \ge 2$, the weighted majority rule giving voter~$0$ weight~$2$ and all others weight~$1$ (\texttt{weightedMajority}) satisfies Neutrality and Positive Responsiveness but fails Anonymity (\texttt{weightedMajority\_not\_anonymous\_but\_neutral\_posResp}).
\item For all $n$, the constant rule \texttt{constPosRule} satisfies Anonymity and Positive Responsiveness but fails Neutrality (\texttt{constPos\_not\_neutral\_but\_anon\_posResp}).
\item For $n \ge 1$, the margin-$\ge 2$ supermajority rule (\texttt{superMajority}) satisfies Anonymity and Neutrality but fails Positive Responsiveness (\texttt{superMajority\_not\_posResp\_but\_anon\_neutral}).
\end{itemize}

Finally, we connect directly back to strict-order SWFs on $m = 2$ alternatives for any odd electorate $n$ ($n \bmod 2 = 1$). Since ties cannot occur, any $F : \mathrm{SWF}\,n\,2$ is uniquely determined by the pair $(0, 1)$ (\texttt{strictOrder2\_eq\_of\_rel01\_iff}), and the strict analogues \texttt{StrictAnonymous}, \texttt{StrictNeutral}, and \texttt{StrictPosResp} uniquely characterize \texttt{strictMajoritySWF n} (\texttt{mays\_theorem\_strict\_odd}).

\section{Lean 4 Verification and Axiom Audit}

Every definition and theorem in \texttt{ArrowMay.lean} (2{,}509 lines, 118{,}294 bytes, 177 top-level declarations) was verified by Lean~4.37.1 with exit code~0, zero errors, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 34 \texttt{\#print axioms} checks recorded verbatim in \texttt{anc/verification.log}: 2 declarations depend on no axioms at all, 1 depends on \texttt{propext, Quot.sound}, 1 depends on \texttt{propext, Classical.choice}, and 30 depend on \texttt{propext, Classical.choice, Quot.sound}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l@{\hspace{6pt}}l@{\hspace{6pt}}l@{}}
\toprule
Result & Lean Declaration (\texttt{ArrowMay.*}) & Verified Axioms \\
\midrule
Asymmetry & \texttt{StrictOrder.asymm} & (none) \\
Dictator SWF & \texttt{dictatorSWF\_unanimous\_iia} & (none) \\
Order extensionality & \texttt{StrictOrder.ext} & \texttt{propext, Quot.sound} \\
Const rule ($\neg$N) & \texttt{constPos\_not\_neutral\_but\_anon\_posResp} & \texttt{propext, Classical.choice} \\
Lexicographic order & \texttt{StrictOrder.score2Order} & \texttt{propext, Classical.choice, Quot.sound} \\
Dictator uniqueness & \texttt{dictator\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Empty electorate & \texttt{arrow\_empty\_voters\_impossible} & \texttt{propext, Classical.choice, Quot.sound} \\
Constant SWF & \texttt{constSWF\_iia\_nondictatorial} & \texttt{propext, Classical.choice, Quot.sound} \\
Borda unanimity & \texttt{bordaSWF\_unanimous} & \texttt{propext, Classical.choice, Quot.sound} \\
Borda non-dictat. & \texttt{bordaSWF\_nondictatorial} & \texttt{propext, Classical.choice, Quot.sound} \\
Unique Condorcet & \texttt{condorcet\_winner\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Condorcet cycle & \texttt{condorcet\_cycle\_3x3} & \texttt{propext, Classical.choice, Quot.sound} \\
$m = 2$ sharpness & \texttt{arrow\_two\_alt\_nondictatorial} & \texttt{propext, Classical.choice, Quot.sound} \\
Field Expansion & \texttt{almostDecisive\_to\_globallyDecisive} & \texttt{propext, Classical.choice, Quot.sound} \\
Complementarity & \texttt{decisive\_compl} & \texttt{propext, Classical.choice, Quot.sound} \\
Intersection closure & \texttt{decisive\_inter} & \texttt{propext, Classical.choice, Quot.sound} \\
Principality & \texttt{ultrafilter\_principal} & \texttt{propext, Classical.choice, Quot.sound} \\
Principal membership & \texttt{ultrafilter\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Arrow (ultrafilter) & \texttt{arrow\_impossibility\_ultrafilter} & \texttt{propext, Classical.choice, Quot.sound} \\
No U+IIA+ND SWF & \texttt{arrow\_no\_nondictatorial} & \texttt{propext, Classical.choice, Quot.sound} \\
Extremal Lemma & \texttt{extremal\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Pivotal existence & \texttt{pivotal\_voter\_exists'} & \texttt{propext, Classical.choice, Quot.sound} \\
Local dictation & \texttt{pivotal\_voter\_is\_local\_dictator} & \texttt{propext, Classical.choice, Quot.sound} \\
Pivotal coincidence & \texttt{pivotal\_voters\_coincide} & \texttt{propext, Classical.choice, Quot.sound} \\
Global dictation & \texttt{pivotal\_voter\_is\_dictator} & \texttt{propext, Classical.choice, Quot.sound} \\
Arrow (pivotal) & \texttt{arrow\_impossibility\_pivotal} & \texttt{propext, Classical.choice, Quot.sound} \\
Count invariance & \texttt{countVote\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
Counts to perm & \texttt{count\_eq\_imp\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
Majority (May) & \texttt{simpleMajority\_satisfies\_may} & \texttt{propext, Classical.choice, Quot.sound} \\
May necessity & \texttt{may\_implies\_simpleMajority} & \texttt{propext, Classical.choice, Quot.sound} \\
May's Theorem & \texttt{mays\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Weighted maj ($\neg$A) & \texttt{\tiny weightedMajority\_not\_anonymous\_but\_neutral\_posResp} & \texttt{propext, Classical.choice, Quot.sound} \\
Supermaj ($\neg$PR) & \texttt{\tiny superMajority\_not\_posResp\_but\_anon\_neutral} & \texttt{propext, Classical.choice, Quot.sound} \\
May (strict, odd $n$) & \texttt{mays\_theorem\_strict\_odd} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{ArrowMay.lean} (namespace \texttt{ArrowMay}; all 34 declarations recorded verbatim in \texttt{anc/verification.log}). Abbreviations: U = Unanimity, D = Dictatorship, ND = Non-Dictatorial, A = Anonymous, N = Neutral, PR = Positively Responsive.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{ArrowMay.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full verification transcript in \texttt{anc/verification.log}). No human author is claimed for the generated proof script or text.

\end{document}